\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{cite,graphicx}
\usepackage[hidelinks,pdftitle={Oscillatory Motions in the Three-Body Problem Have Positive Measure},pdfauthor={Qiyuan Gu}]{hyperref}
\usepackage[all]{hypcap}
\usepackage[nameinlink,noabbrev,capitalise]{cleveref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\Crefname{section}{Section}{Sections}
\Crefname{lemma}{Lemma}{Lemmas}
\Crefname{theorem}{Theorem}{Theorems}
\Crefname{proposition}{Proposition}{Propositions}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\id}{\mathrm{id}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\osc}{\mathrm{OS}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\D}{\mathrm D}

\title{Oscillatory Motions in the Three-Body Problem\\ Have Positive Measure}
\author{Qiyuan Gu\thanks{University of Chicago, Chicago, IL, USA. Email: \texttt{phoenix1203@uchicago.edu}.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We prove that for every choice of three positive masses the set of initial conditions for two-sided oscillatory motion in the spatial Newtonian three-body problem has positive Lebesgue measure. This disproves the zero-measure conjecture and answers a question posed in 1970 by Alexeyev, whose study of final motions began at Kolmogorov's suggestion. At each stage we pack a cube in a bounded section with disjoint images of a single set of initial conditions. The images correspond to successive visits of the same trajectories between two large excursions. By deforming the small cubes in this packing symplectically, we cancel the accumulated error to high order and retain positive volume in the limit.
\end{abstract}

\section{Introduction}

A system of three gravitating bodies can reach arbitrarily large diameters and still return infinitely often to a bounded region. Chazy singled out this possibility in his classification of final motions \cite[p.~108]{Chazy}. Sitnikov constructed such \emph{oscillatory motions} in the restricted isosceles problem and described the extension to a small positive third mass \cite[pp.~303, 306]{Sitnikov}.

In 1954 Kolmogorov drew Alexeyev's attention to the study of final motions. At the 1970 International Congress of Mathematicians in Nice, Alexeyev asked whether oscillatory motions have positive or zero measure in the twelve-dimensional phase space, and asked the same question for motions oscillatory in both time directions \cite[pp.~893, 898]{AlexNice}. The two-sided case is the only entry of undetermined measure in his later table of final motions at negative energy \cite[Table~2 and p.~187]{AlexSurvey}. Arnol'd emphasized the problem at the conference marking Alexeyev's seventieth anniversary \cite[p.~3]{GK}. We disprove the zero-measure conjecture stated in \cite[Conjecture~1.2]{GLS}.

Fix masses $m_1,m_2,m_3>0$. With the center of mass at rest at the origin the phase space is
\[
 \mathcal M=\left\{(q,p)\in(\R^3)^6 \,:\,
 \sum_{\ell=1}^3 m_\ell q_\ell=0,\quad \sum_{\ell=1}^3 p_\ell=0,\quad
 q_\ell\ne q_r\ \text{for }\ell\ne r\right\}.
\]
In units with gravitational constant one, the Hamiltonian and the diameter are
\[
 \mathcal H(q,p)=\sum_{\ell=1}^3\frac{|p_\ell|^2}{2m_\ell}
       -\sum_{\ell<r}\frac{m_\ell m_r}{|q_\ell-q_r|},
 \qquad D(t)=\max_{\ell<r}|q_\ell(t)-q_r(t)|.
\]
Let $\osc^\pm$ consist of the initial conditions in $\mathcal M$ for which the ordinary solution exists on the corresponding closed half-line and
\[
 \liminf_{t\to\pm\infty} D(t)<\infty,\qquad
 \limsup_{t\to\pm\infty} D(t)=\infty.
\]

\begin{theorem}\label{thm:main}
For every choice of three positive masses, $\osc^-\cap\osc^+$ has positive Lebesgue measure in $\mathcal M$.
\end{theorem}

In the isosceles problem Alexeyev used symbolic dynamics to prescribe successive excursions \cite[\S8]{AlexSurvey}. In the planar three-body problem Guardia, Mart\'in, Paradela and Seara constructed two-sided oscillatory motions for any positive masses not all equal \cite[Theorems~1.3 and~1.4]{GMPS}. For the restricted Sitnikov and planar circular problems, Gorodetski and Kaloshin proved full Hausdorff dimension of the two-sided oscillatory set for residual sets of parameters in suitable open sets \cite[Theorems~2 and~3]{GK}. At rapidly decreasing scales one can lose a fixed fraction of volume at every step and still obtain full dimension.

A family of trajectories carrying little flux through a distant section can cross a bounded section many times in disjoint sets. We construct these visits recursively, fitting many copies of one passage between two new large excursions.

We normalize the total mass to one and the energy to $-1/2$. At fixed angular momentum magnitude $j>0$, reduction by rotations and passage to a transverse section leave three canonical pairs. Section volume is given by $\omega_{\rm red}^3/3!$ for the reduced form on the section. A passage follows the forward regularized flow between two specified domains. Its designated visits need not be first returns.

\begin{proposition}\label[proposition]{prop:passages}
For any fixed positive mass fractions and any $\varepsilon>0$ there is a compact set $I_*\subset(0,\varepsilon)$ of positive length with the following property. For every $j\in I_*$ there are passages $\mathcal P_i$, $i\ge i_0$, whose entrance domains $A_i$ and exit domains lie in a common compact part of a regular section. There are integers $N_i$ and numbers $d_i\to\infty$ such that
\begin{enumerate}
\item[\rm(i)] During $\mathcal P_{i+1}$ each trajectory reaches diameter at least $d_{i+1}$, makes $N_i$ successive passages $\mathcal P_i$, and again reaches diameter at least $d_{i+1}$.
\item[\rm(ii)] The maps $F_{i,a}:A_{i+1}\to A_i$ to the $N_i$ entrances, $0\le a<N_i$, are symplectic embeddings with pairwise disjoint images.
\item[\rm(iii)] For each $j\in I_*$ the section volumes satisfy
\[
                 \lim_{i\to\infty}\vol(A_i)\prod_{\ell=i_0}^{i-1}N_\ell>0 .
\]
\end{enumerate}
At each stage the domains and maps vary continuously on a finite compact partition of $I_*$.
\end{proposition}

\begin{figure}[ht]
\centering
\includegraphics[width=.93\linewidth]{passages.pdf}
\caption{A passage $\mathcal P_{i+1}$ and two levels of visits. The region marked $a$ is $F_{i,a}(A_{i+1})$. For each $b$ the same embedding $F_{i-1,b}$ carries all these regions into $A_{i-1}$.}\label{fig:passages}
\end{figure}

\begin{proof}[Proof of \cref{thm:main} from \cref{prop:passages}]
Fix $j\in I_*$. For a subset $E$ of $A_{i+1}$ put
\[
 \mathcal V_i(E)=\bigcup_{a=0}^{N_i-1}F_{i,a}(E),
 \qquad E_i=\mathcal V_{i_0}\cdots\mathcal V_{i-1}(A_i)
 \quad (E_{i_0}=A_{i_0}).
\]
By (ii), $\mathcal V_i$ preserves inclusions and multiplies section volume by $N_i$. Since $\mathcal V_i(A_{i+1})\subset A_i$, the sets $E_i$ decrease in the single bounded section domain $A_{i_0}$, as illustrated in \cref{fig:passages}. Thus
\begin{equation}\label{eq:intersection}
 \vol\left(\bigcap_{i\ge i_0} E_i\right)
       =\lim_{i\to\infty}\vol(A_i)\prod_{\ell=i_0}^{i-1}N_\ell>0.
\end{equation}
Every point of this intersection occurs between the two excursions in (i) for each $i>i_0$. Beyond the excursions in both directions lie the two bounded ends of $\mathcal P_i$.

With $j$ retained the finite unions are Borel, so Fubini's theorem gives positive measure in the six section coordinates and $j$. The section lies away from collisions and relative equilibria. In the regular coordinates of \cite[\S26.2]{OII}, varying the pole of angular momentum supplies two variables, rotation about the pole supplies one, and a short flow interval supplies one more. Finally $(q,p)\mapsto(a^2q,p/a)$ varies the energy through $-1/(2a^2)$ and scales time by $a^3$. This gives positive twelve-dimensional Lebesgue measure.

In the three-body problem every finite singularity is a collision \cite[p.~121]{Sundman}. By Fleischer and Knauf \cite[Example~2.2 and Theorem~2.5]{FK}, the initial conditions leading to a collision have Lebesgue measure zero. Separation of the center of mass and time reversal give the same conclusion for centered data in both time directions. Almost every motion in the set just constructed is therefore complete, and its regularized passages agree with the ordinary solution. Since $D$ is bounded on each compact time interval, the large diameters on the two sides of the visit occur at unbounded times in both directions. The bounded ends beyond them give the required finite lower limits. Rotations, time translation and similarity preserve both conditions.
\end{proof}

The main difficulty in proving \cref{prop:passages} is the accumulation of errors. Suppose the $N_i=n^6$ visits are placed in a regular grid in $A_i$, each at linear scale about $1/n$. A translation error in the previous passage is magnified by $n$ in the new coordinates and may be repeated $n^6$ times with the same sign. Rotations can cancel translations, but even averaging over all unitary rotations leaves the quadratic Hamiltonian $|x|^2$ unchanged. We use the freedom to change the \emph{shapes} of the cubes. In \cref{sec:packing} we show that the first variation of an average of Hamiltonians under these changes has a right inverse modulo constants. The resulting deformations are smaller than the gaps in a packing whose volume fractions have positive product.

The small sections and scattering maps of OpenAI \cite{OII,OIII} realize a fixed finite list of operations to increasing accuracy. To implement a growing number of visits with one list, we distinguish the cubes by their position on the section (\cref{sec:sections,sec:operations}). By prescribing the first variation of a return in the masses and angular momentum, we recover more digits of these parameters at each scale (\cref{sec:parameters}). We combine the two constructions in \cref{sec:construction}.

\section{Cancellation in a symplectic packing}\label{sec:packing}

Let $Q=[-1/2,1/2]^6$ with coordinates $x=(q,p)$, symplectic form $\omega=\sum_{\ell=1}^3\mathrm d q_\ell\wedge\mathrm d p_\ell$ and Hamiltonian fields $X_H=J\nabla H$, where $J(q,p)=(p,-q)$. If $T^*\omega=r^2\omega$, then
\begin{equation}\label{eq:pullback}
       (\D T)^{-1}X_H(T)=r^{-2}X_{H\circ T}.
\end{equation}
Thus the sum of the conjugated errors is governed to first order by the nonconstant part of a sum of Hamiltonians. Cancellation of jets at one point is possible when the common domain of the charts can be shrunk after their construction \cite[Lemma~22.3]{OII}. Here the domain is fixed and we need cancellation throughout it.

The effect of moving a face can be seen in one canonical pair. On two squares of side $0<r<a$ centered at $(\pm a,0)$ the average of $H(q,p)=q^2$ in the two affine charts is $a^2+r^2q^2$. With $t=r/(2a)$ consider instead the area-preserving changes of shape in \cref{fig:deform},
\[
    (q,p)\longmapsto(\pm a,0)+
    r\left(\frac{q}{1\pm tq},\,p(1\pm tq)^2\right).
\]
The horizontal displacement $\mp rtq^2$ to first order in $t$ contributes $-2artq^2$ to the average, cancelling $r^2q^2$. In fact the new average is $a^2+2r^2t^2q^4/(1-t^2q^2)^2$. We shall vary all the charts simultaneously to achieve this cancellation for every polynomial of bounded degree.

\begin{figure}[ht]
\centering
\includegraphics[width=.75\linewidth]{deformation.pdf}
\caption{The dashed squares and their deformed images. Both vertical sides of each square move towards the axis $q=0$. The change in height preserves area.}\label{fig:deform}
\end{figure}

For a polynomial $H$ let $\|[H]\|$ be the largest absolute value of a nonconstant coefficient, with norm zero for constants. The centers of the $b^6$ congruent subcubes of $Q$ are
\[
             c_v=b^{-1}(v+\tfrac12\mathbf 1)-\tfrac12\mathbf 1,
             \qquad v\in\{0,\ldots,b-1\}^6 .
\]
A shear with Hamiltonian $a\ell^d$, for a linear form $\ell$, is the symplectic map $x\mapsto x+ad\ell(x)^{d-1}J\nabla\ell$. This includes translations.

\begin{lemma}\label[lemma]{lem:average}
Fix positive integers $h,K$. For all sufficiently large powers of two $b$ and $1/2\le\lambda\le1$ there are polynomial symplectic automorphisms $g_v$ of $\R^6$ such that
\begin{equation}\label{eq:average}
 \left\|\left[b^{-6}\sum_v H\left(c_v+\frac{\lambda}{b}g_v(x)\right)\right]\right\|
 \le C b^{-K}\|[H]\| \qquad(\deg H\le h).
\end{equation}
In coefficients $g_v=R_v+O(b^{-1})$, where $R_v$ is a symplectic signed permutation. Each map is a product of $R_v$ and a bounded number of shears of bounded degree. The permutation and the list of powers of rational linear forms depend only on $v_1$ modulo a fixed power of two. The shear coefficients are rational polynomials in $c_v,b^{-1},\lambda,\lambda^{-1}$. The same bounds hold for the inverses with $R_v^{-1}$.
\end{lemma}

\begin{proof}
We construct a right inverse for the first variation of the average. The two ingredients are the freedom to orient each chart and the linear independence of the gradients of the nonconstant monomials.

Identify $q_j+\mathrm i p_j$ with $z_j$. List all permutations of the three complex coordinates with independent factors $1,-1,\mathrm i,-\mathrm i$ and complete the list to length $s$ a power of two by adding pairs $I,-I$. The resulting $R_\nu$ sum to zero and span $M_3(\C)$ over $\R$, since changing one factor isolates a matrix entry. Consequently
\begin{equation}\label{eq:span}
             (F_\nu)_\nu\longmapsto \sum_{\nu=0}^{s-1}R_\nu J\nabla_x F_\nu
\end{equation}
maps real polynomial potentials onto all real vector polynomials. Indeed in any one complex output component we obtain $(\partial_{q_j}+\mathrm i\partial_{p_j})F$ with $F$ complex by using two real potentials. This operator is $2\partial_{\bar z_j}$, onto by integration of monomials in $z,\bar z$. The construction works over rational real and imaginary coefficients and allows additional polynomial variables.

Put $u=1/b$, $\nu=v_1\bmod s$ and start with $g_v=R_\nu$. For polynomials $f_\nu(c)$, summing powers on the arithmetic progressions shows that $b^{-6}\sum_v f_\nu(c_v)$ is polynomial in $u$ for $s\mid b$. Its constant term is $s^{-1}\sum_\nu\int_Q f_\nu(c)\dd c$. In particular the terms of orders zero and one of the average in \eqref{eq:average} are constant in $x$, the latter because $\sum R_\nu=0$.

Suppose the nonconstant terms through order $l\ge1$ have vanished. Precomposing $g_v$ by
\[
        x\longmapsto x+u^l J\nabla_x F_\nu(c_v,x)+O(u^{2l})
\]
changes the coefficient at order $l+1$ by
\begin{equation}\label{eq:variation}
 \frac{\lambda}{s}\int_Q \nabla H(c)\cdot
                \sum_\nu R_\nu J\nabla_x F_\nu(c,x)\dd c
\end{equation}
and leaves the lower coefficients fixed. Such a precomposition is polynomial and exactly symplectic if we polarize $F_\nu$ in $x$ into powers of rational linear forms and compose the associated shears with coefficients multiplied by $u^l$.

Let $H_1,\ldots,H_e$ be the nonconstant monomials of degree at most $h$. Their gradients have positive definite Gram matrix in $L^2(Q)$. Its inverse gives rational vector polynomials $W_j$ with $\int_Q\nabla H_i\cdot W_j\dd c=\delta_{ij}$. For prescribed $A_j(x)$, choose the sum in \eqref{eq:span} to be $(s/\lambda)\sum_j W_j(c)A_j(x)$. Then \eqref{eq:variation} equals $A_i(x)$ for $H=H_i$. Taking the negatives of the unwanted coefficients gives the induction simultaneously for all $H_i$.

After the orders below $K$ have been treated, the remaining polynomial in $u$ has bounded degree and bounded coefficients uniformly in $\lambda$. All corrections have positive order in $u$, and only rational operations and Laurent powers of $\lambda$ were used. Reversing the shears proves the inverse bounds.
\end{proof}

To apply \eqref{eq:average} to a smooth error on $Q$, we use two scales. On the larger scale we approximate the error by a polynomial. The smaller cubes within each block perform the cancellation. From now on $h=K=48$. We use the maximum of the sup norms of all derivatives through order $h$ for the $C^h$ norm. For a large power of four $n$, put $b=\sqrt n$, $\delta=b/n$. Divide $Q$ into $b^6$ blocks of side $\delta$ and each block into $b^6$ cubes of side $1/n$. For a block centered at $c$ use the same maps from \cref{lem:average} and put
\begin{equation}\label{eq:T}
 T_a(x)=c+\delta c_v+r g_v(x),\quad r=\lambda/n,\quad
            0\le a<N=n^6 ,
\end{equation}
where $a$ numbers all the small cubes in any order. Suppose that
\begin{equation}\label{eq:gap}
 \tfrac14 n^{-1/4}\le 1-\lambda\le 2 n^{-1/4},
 \qquad Q_n=(1+n^{-1/2})Q,\quad X_n=(1+2n^{-1/2})Q .
\end{equation}
Since $R_vQ=Q$ and $b^{-1}=o(1-\lambda)$, each $T_a(X_n)$ lies at distance at least $c_0n^{-5/4}$ inside the faces of its cube for an absolute $c_0>0$. Also $T_a^*\omega=r^2\omega$, so that the $T_a(Q)$ occupy volume $\lambda^6$.

\begin{lemma}\label[lemma]{lem:compose}
Let $P$ be symplectic on a neighborhood of $Q_n$ with $E=\|P-\id\|_{C^h(Q_n)}\le n^{-32}$. Set $G_a=T_a^{-1}PT_a$ and suppose $\|B_a-\id\|_{C^h(X_n)}\le d\le n^{-100}$ for $0\le a\le N$. Then
\[
 \mathcal F=B_NG_{N-1}B_{N-1}\cdots G_1B_1G_0B_0
\]
is defined on $Q_n$ with all intermediate arguments in $X_n$, and
\begin{equation}\label{eq:contract}
 \|\mathcal F-\id\|_{C^h(Q_n)}\le C\big(n^{-16}E+n^{14}E^2+n^6d\big).
\end{equation}
Every initial composition differs from the identity in $C^h(Q_n)$ by at most $C(n^7E+n^6d)$.
\end{lemma}

\begin{proof}
Write $P=\id+e$. Expanding the bounded-degree polynomial $g_v^{-1}$ in the increment $e(T_a)/r$ gives
\begin{equation}\label{eq:firstvar}
 G_a=\id+(\D T_a)^{-1}e(T_a)+O_{C^h}(n^2 E^2).
\end{equation}
The increments have total $C^h$ norm $O(n^7E+n^6d)=o(n^{-1/2})$. For $\|V-\id\|_{C^h}\le1$, composing an increment with $V$ costs a bounded factor by the chain rule. Summation up to any intermediate step proves the domain and initial composition bounds by induction.

To apply \cref{lem:average} without losing a derivative, we replace $e$ by a Hamiltonian polynomial \emph{on each block}. The symplectic identity reads
\[
 J\D e+(\D e)^tJ=-(\D e)^tJ\D e.
\]
For the Taylor polynomial $w(y)$ of degree $h-1$ of $-Je(c+y)$, the coefficients of $\D w-(\D w)^t$ are therefore $O(E^2)$. Differentiating $H_c(y)=\int_0^1 w(ty)\cdot y\dd t$ gives $\nabla H_c=w+O(E^2)$ in coefficients. Let $V$ be the initial composition immediately before $G_a$. Taylor's formula gives
\begin{equation}\label{eq:tay}
 e(T_a V)=J\nabla H_c(T_a V-c)+O_{C^h}(\delta^h E+E^2).
\end{equation}
Indeed the derivatives of order $j\le h$ of the remainder on the block are $O(E\delta^{h-j})$, and each positive-order derivative of $T_a V$ is $O(n^{-1})$.

By \eqref{eq:pullback} the polynomial term in \eqref{eq:firstvar} is $r^{-2}X_{H_c(T_a-c)}$ evaluated at $V$. Before evaluation its $C^{h+1}$ norm is $O(nE)$ by bounded degree. Replacing $V$ by $\id$ in it costs $O(nE(n^7E+n^6d))$ in $C^h$ per visit. Now \eqref{eq:average} applies in each block to $H(y)=H_c(\delta y)$, whose coefficients are $O(E)$. The sum of these terms over all blocks has $C^h$ norm at most $C n^6 r^{-2} b^{-K} E$.

The full displacement is the sum of the increments evaluated at the successive initial compositions. Adding the remainders in \eqref{eq:firstvar} and \eqref{eq:tay}, the replacement errors and the $B_a$ increments gives
\[
 C\big(n^8 b^{-K}E+n^7\delta^h E+n^{14}E^2+n^6d\big),
\]
which implies \eqref{eq:contract}.
\end{proof}

\section{Returns to a bounded section}\label{sec:sections}

We describe the three kinds of maps used to build $\mathcal P_i$. Returns at one scale will place a point in a chosen cube of \eqref{eq:T}. Maps between scales will supply the factor $r$. A third family will give both the large excursions and the information about the parameters needed to return from them.

Let $\mu_1,\mu_2,\mu_3$ be the mass fractions in nondecreasing order and put
\[
       \alpha=(j,\mu_1,\mu_2),\qquad \mu_3=1-\mu_1-\mu_2.
\]
In differentiating with respect to $\alpha$ we keep the labels fixed, including at a mass tie. We use the section of \cite[Theorem~1.2]{OII}. In the notation of \cite[(4.1)]{OIII} we take $\delta_c=0$. The internal Hamiltonian is then that of the isolated triple with total mass one and energy $-1/2$. All maps act modulo rotations, and all passages of the flow are traversed forwards.

\subsection{Returns at one scale and between scales}

The following properties are supplied by \cite[Theorems~1.2 and~22.1, Proposition~26.1]{OII} and \cite[Proposition~4.2]{OIII}. On a distinguished section $W$ one prescribes a finite cyclic list of maps between boxes. At a given step there may be several branches. The input boxes must be pairwise disjoint and the images pairwise disjoint, in both cases after a fixed small enlargement. The prescribed maps include words in dyadic translations, linear symplectic shears within and between pairs, and shears adding a signed dyadic multiple of the square of a coordinate to its conjugate. In particular, different states of a finite program can occupy separate translates of a box.

After fixing the list, a differentiation order and an accuracy exponent $P_0$, one can take an arbitrarily large radix $M=2^m$ with any fixed divisibility of $m$. The construction holds near a reference parameter with $j$ arbitrarily small and positive. At depth $k$ write $W_k$ for the copy of $W$ and $\tau=M^{-k}$. All copies lie in a common bounded section, called the root section. The symplectic form at $W_k$ is $S_k\omega$, with $S_k$ constant at fixed parameters and
\begin{equation}\label{eq:action}
                  S_k=\tau^2(\chi_0+o(1)),\qquad \chi_0=\chi_0(\alpha)>0 .
\end{equation}
In depth coordinates the prescribed returns have error $O(\tau^{P_0})$ through the requested derivative order on the enlarged boxes.

There are also two routes between $W_k$ and $W_{k+1}$. From depth $k+1$ to depth $k$ the map in centered coordinates is $z\mapsto M^{-1}z+O(\tau^{P_0})$. The reverse journey uses another route, with this estimate for its inverse. Thus on a slightly smaller domain it gives $z\mapsto Mz+O_M(\tau^{P_0})$, including derivatives. Both maps preserve the physical section forms exactly.

These routes use the ordinary auxiliary boxes of \cite[\S23.5, p.~216]{OII}. They are available together with the outer boxes in \cite[\S4.3, p.~25]{OIII}. At the interrupted step in the shallower list, one site receives the image from depth $k+1$ and has only an outgoing path in the list. A separate site has only an incoming path and sends its points to depth $k+1$. Translations at the adjacent steps join the two paths to separate places on $W_k$. In the outer boxes the continuations to the root use a central region, leaving room for any fixed finite number of disjoint bands on each side \cite[\S26.1]{OII}.

\subsection{Passages through the root section}\label{ssec:long}

On a sending band and a receiving band use the wide positions $u$ and signed narrow momenta $v$ of \cite[\S4.3]{OIII}. The corresponding root coordinates are $Y=\tau^3u$, $X=v/\tau$. Including the short transfers to and from the bands, a passage has two descriptions,
\begin{equation}\label{eq:cross}
  (u^r,v^r)=f_\alpha(u^s,v^s),\qquad
  (v^s,v^r)=\mathcal C_\alpha(u^s,u^r).
\end{equation}
The superscripts indicate sending and receiving. The first map is symplectic. In the second, called the crossed map, the two positions are prescribed independently. For both kinds of passage below they range over fixed smaller bands and $v^s,v^r=O(\tau)$.

Compact passages are the transverse returns of \cite[Theorem~1.2(4)]{OII}. For a long passage take body one as the outer body, so that $\mu_1<\mu_2+\mu_3$ even on a neighborhood of the given masses. By \cite[Proposition~6.1]{OIII} we can prescribe the number $N_R$ of binary apocenter steps between two fixed distant cuts, with
\begin{equation}\label{eq:count}
 N_R\sim\frac{2\pi\,2^{-3/2} R^{3/2}}{T_{\rm bin}(\mu)},\qquad
 T_{\rm bin}(\mu)=2\pi(\mu_2\mu_3)^{3/2}/\sqrt{\mu_2+\mu_3}.
\end{equation}
We use the rounding rule of \cite[\S6.1]{OIII} with mass approximations tending to the given masses, and keep the integer fixed in all evaluations and derivatives of that passage. Its duration between the cuts is $O(R^{3/2})$ and the second position moment integrated between them has norm bounded below by $c R^{7/2}$ by \cite[(6.2)]{OIII}. Thus the diameter reaches at least $c'R$.

We use the quantitative bounds of \cite[Propositions~5.2, 5.3 and~6.1]{OIII}. Near the matched states the analytic bounds and reciprocal radii for \eqref{eq:cross} and the inverse of $f_\alpha$ are at most $C(R/\tau)^C$, with $R=1$ in the compact case. These bounds include parameter variations and control perturbations along the passage in the scaled coordinates there. The exponents for first derivatives and inverse radii are independent of the prescribed accuracy of the section maps.

For $k=O(\log L)$ and $R$ at most a fixed power of $L$, these same results give evaluation of the finite-depth maps and any fixed jets to $O(L^{-P})$ for each fixed $P$. They use uniform NC circuits, that is, circuits of polynomial size and polylogarithmic depth in the input length $O(\log L)$ with the uniformity of \cite[\S30]{OII}. For direct and inverse evaluation the data must lie inside the analytic neighborhoods by a power of $L$. The branch choices and rational starting approximations are finite data \cite[\S\S26.2 and~30]{OII}. The parameters themselves will be supplied as finite strings.

We need variation of $j$ on a common interval. One \emph{reading} is a scalar component of $v^s/\tau$ or $v^r/\tau$ in the crossed map, with the wide variables held fixed.

\begin{lemma}\label[lemma]{lem:rank}
For any fixed finite number of triples of compact passages one can choose disjoint bands, prescribed interior positions and one reading per passage so that on a closed interval $I\subset(0,\varepsilon)$ of positive length the following holds. The Jacobian in $\alpha$ of each triple of readings has determinant of absolute value at least $c\tau^9$ for all large $k$. The bound holds for positions converging uniformly to the prescribed ones and for parameters within $o(\tau^9)$ of the fixed masses and a $j\in I$.
\end{lemma}

\begin{proof}
By \cite[Proposition~4.3 and its proof, p.~28]{OIII} the bands can be reserved before $M$ and the root are chosen. For each triple the finite determinant differs by $o(\tau^9)$ from a limiting determinant at $Y=\tau^3u$, where $u$ comprises the six independent wide three-vectors. The latter determinant has a nonzero Taylor coefficient of degree at most three at the reference parameters. The reserved nodes determine all polynomials of that degree.

At the given masses take an open interval of spins on which some such coefficient for each triple stays nonzero. For the first triple let $d$ be the lowest degree whose homogeneous part is not identically zero on this interval. All lower parts vanish there. At one reserved node the degree-$d$ part is bounded away from zero on a smaller interval, so the limiting determinant there has magnitude at least $c\tau^{3d}$, also for positions tending to the node. Successively restricting the interval for the remaining triples and taking a closed subinterval proves the assertion. The parameter perturbations cost $o(\tau^9)$ by the bounded derivatives of the limiting rows.
\end{proof}

\section{Distinguishing the cubes}\label{sec:operations}

The boxes of \cref{sec:sections} have fixed separations, whereas the distance from a packed image to a subdivision plane tends to zero. We first recall how section coordinates can hold discrete data as well as a continuous displacement. We then give a polynomial symplectic map that separates the two sides of a subdivision plane enough for a fixed branch test.

\subsection{Digits and displacements}

At depth $k$ set
\begin{equation}\label{eq:L}
 H=\kappa mk,\quad L=2^H,\quad \tau=L^{-1/\kappa},\quad
 t=L^{-10^{-5}},\quad R=2^{\lfloor\rho H\rfloor},\quad \eta=10^{-7}.
\end{equation}
By taking the integer $\kappa$ large and the rational $\rho>0$ small in \eqref{eq:L}, we can make each of the finitely many bounds $C(R/\tau)^C$ needed below smaller than $L^\eta$. The order of the choices is given in \cref{ssec:orders}.

We use the reduced coordinates of \cite[Lemmas~7.1--7.3 and \S8.1]{OIII}, with our $L$ corresponding to $L^A$ there. The \emph{header} is a short record holding the program, counters and temporary bits. It is stored on two position axes by symplectic changes of coordinates of the form
\begin{equation}\label{eq:header}
    (q,p)\longmapsto (a+q/\Lambda,\Lambda p),\qquad
    a=\sum_{\ell=1}^l e_\ell r_0^{-\ell},\quad \Lambda=r_0^l .
\end{equation}
The radix $r_0$ is a fixed power of two and the symbols $e_\ell$ leave gaps between leading digits. Before the change of coordinates, $(q,p)=O(t)$. A sufficiently small fixed fraction of $H$ symbols fits on either axis. We choose this fraction so the product of the factors $\Lambda$ is $o(1/t)$. Moving the leading symbol of one string to the front of the other distinguishes both input and output branches. The whole header can be held on one pair while another pair is used.

For the longer strings put $a_s=2^{20}$, $\sigma=2^{a_s}$,
$\ell(\theta)=\lfloor \theta H/a_s\rfloor$ and $h_s=\ell(.87)$. We take $10^5a_s\mid m$. Between operations the six coordinates before \eqref{eq:header} have the form
\begin{equation}\label{eq:static}
 t\xi+U,\qquad \xi_j=\sum_{\ell=1}^{h_s} d_{j\ell}\sigma^{-\ell},
 \qquad -2^{a_s-7}\le d_{j\ell}<2^{a_s-7},\quad d_{j\ell}\in\Z .
\end{equation}
Each digit holds $a_s-6$ bits, with zero encoded by zeros. Unused digits are zero. Our displacements $U$ will have size at most $L^{-.90}$ at these points. In units of $t$ the operation
\[
          (Q',P')\longmapsto
          \big(\sigma Q'-d,(P'+d)/\sigma\big)
\]
moves the first position digit $d$ to the conjugate axis \cite[(8.2)]{OIII}. Either axis may be the source. A read moves the preceding digits, copies the desired bit by addition modulo two, and reverses the moves. The bounds in \eqref{eq:static} leave a fixed margin at every exposed digit.

We record the other consequences of these rules used in the proof.
\begin{enumerate}
\item A bit computed by a uniform NC circuit on readable operands can be added modulo two to a target bit, with the working space restored. Indeed recursive evaluation of the output gate uses space polynomial in $\log H$ and time $2^{o(H)}$ before the reversible simulation of \cite[Lemma~7.3]{OIII}. This also allows $o(H)$ changing bits in the header. Permutations of the stored bits and additions controlled by unchanged fields preserve $U$.
\item For a shear whose Hamiltonian uses at most one axis of each pair, move all digits on each such axis to its conjugate. The exposed variable is $\sigma^{h_s}$ times its displacement, so in the Hamiltonian each such argument is divided by $\sigma^{h_s}$. The elementary quadratic and cubic coefficients must then be bounded, and translations must be $O(t)$. If the final displacements fit, the inverse digit moves have the same margins as clearing the final data. Coefficients specified by bit queries may be applied one binary contribution at a time with a common sign \cite[pp.~63--64]{OIII}. A linear symplectic map of norm and inverse norm at most $K_0$ factors into a bounded number of linear shears with coefficients and partial products bounded by $C K_0^C$ \cite[Lemma~8.1]{OIII}.
\item A coordinate lying in separated bands after division by a dyadic scale $a=O(t)$, $a^{-1}\le L^C$, can be tested by reciprocal doublings on its pair. The label is copied and the doublings undone \cite[p.~53]{OIII}. On an occupied axis one first moves the digits as above, multiplying the test scale by the same factor $\sigma^{h_s}$.
\item With the factor $1/t$ in \cite[\S7.5]{OIII} the transfer to an outer band is
\begin{equation}\label{eq:gateway}
               (tQ',tP')\longmapsto(u_b+t^2 Q',P').
\end{equation}
Here $Q'=O(1)$ and $P'=o(1)$. The prescribed $u_b$ includes on one axis the $o(1)$ contribution of the header, padded with leading zeros. It is known from the header at transfer. The receiving side implements the inverse placement.
\end{enumerate}
These statements describe nominal maps, with the synthesized coefficients taken exactly. As in \cite[\S\S7.6 and~8.3]{OIII} this amounts to inserting corrections smaller in any fixed derivative order than any prescribed power $L^{-P}$. We estimate the effect of removing them below.

\subsection{Comparison and change of depth}

Let $n$ be a power of two tending to infinity with $\log n=o(H)$, and suppose
\begin{equation}\label{eq:zeta}
           L^{-1}n^{-C}\le\zeta\le L^{-.91}
\end{equation}
for a fixed $C$. We assume that lengths and coefficients are accessible by bit queries.

\begin{lemma}\label[lemma]{lem:fine}
In coordinates $x=U/\zeta$ one can perform the following nominal operations.
\begin{enumerate}
\item[\rm(i)] Apply any fixed product of shears generated by powers of fixed linear forms, or its inverse, on boxes of size $n^{O(1)}$ with coefficients of size $n^{O(1)}$.
\item[\rm(ii)] For dyadic $\zeta$, add the sign bit of $x_j$ to a header bit, leaving $x$ unchanged, if $|x|_\infty\le2$ and $|x_j|\ge n^{-3}$.
\end{enumerate}
Before realization on the section, the number of elementary factors and the norms of the first derivatives of all partial compositions in displacement coordinates are bounded by powers of $n$.
\end{lemma}

\begin{proof}
A Hamiltonian $H_0(x)$ becomes $\zeta^2 H_0(U/\zeta)$ in $U$ coordinates. For a cubic the coefficient is at most $L n^{O(1)}$ and clearing its axis supplies a factor $\sigma^{-3h_s}=O(L^{-2.61})$. The quadratic and linear bounds follow in the same way. A fixed symplectic linear change makes any nonzero fixed linear form a coordinate.

For $d\ge4$, the Poisson bracket of $q_1^2q_2$ and $q_1^{d-2}p_2$ is $q_1^d$ and commutes with both. The commutator of the two flows in the appropriate order realizes its flow exactly. Each of the two lower-degree Hamiltonians polarizes into powers of linear forms in commuting coordinates, so induction proves (i). All partial compositions have polynomial bounds in $n$ by fixed degree and length. Thus their displacements fit \eqref{eq:static}.

For (ii) a signed symplectic permutation puts the tested coordinate first. Use reciprocal scalings on two pairs to give positions $X=x_1/2$, $Y=n^{-4}x_2$. We iterate the cotangent lift of the polynomial diffeomorphism
\begin{equation}\label{eq:test}
      (X,Y)\longmapsto \big(f(X)-Y/32,X\big),\qquad
                            f(X)=(3X-X^3)/2 .
\end{equation}
It is the shear $Y\mapsto Y-32 f(X)$ followed by $(X,Y)\mapsto(-Y/32,X)$. The first lift has Hamiltonian $-32 f(X)p_Y$, so both lifts are covered by (i).

Initially $|Y|\le |X|$. By oddness it suffices to take $X>0$. While $X<1/2$ the new first coordinate is at least $(11/8-1/32)X>4X/3$, so the inequality $|Y|\le X$ persists. The first coordinate cannot exceed $33/32$. Once it reaches $1/2$ it stays in $[1/2,33/32]$, since $11/16\le f(X)\le1$ there and $|Y|\le33/32$. Thus $16\log_2 n$ steps suffice. The base points stay in a fixed compact set where the differentials of \eqref{eq:test} and its inverse, and their first derivatives, are bounded. The chain rule gives bounds $C^{O(\log n)}$ for the first two derivatives of the iterates and their inverses. These bound the momenta and first derivatives of the cotangent lifts by powers of $n$.

The two signs now lie in fixed separated bands at displacement scale $2\zeta$. After reading the band we apply the inverse word by forward instructions. This restores every continuous coordinate.
\end{proof}

A comparison with a subdivision plane is preceded and followed by opposite translations. To read an address we record the successive bits in a blank field, add them modulo two to the target, then repeat the tests in reverse order to clear the field. This costs $O(\log n)$ header bits. Each completed comparison has identity differential on its branch.

There is a different separation issue at a change of depth. The radix $M$ is chosen after the branch tests have been fixed. Immediately after contraction by $1/M$, the leading digit of the header would have gaps of order $1/M$. We use the number of doublings needed to restore a marked coordinate.

\begin{lemma}\label[lemma]{lem:link}
With $m$ in the header, rules independent of $m$ transmit the header and data $z=O(t)$ in the coordinates before \eqref{eq:header} one level towards the root, restoring the header and replacing $z$ by $z/M$. The other auxiliary route gives the inverse prescription in forward time. Over $g$ links with $g\log M=o(H)$ the header length may be kept fixed with a counter, provided the data fit at the larger end of the transport. All nominal partial compositions have derivative bounded by a fixed power of $L$ in depth coordinates.
\end{lemma}

\begin{proof}
Put $r'=1/M$. Place the header on the first position axis by \eqref{eq:header}. A fixed dyadic marker puts this position in $[a_0,5a_0/4]$ inside the fixed site. After the link multiplies all coordinates by $r'$, add a fixed small dyadic $c>0$ to the first momentum. Double the first position and halve its momentum until the marked band is reached. There are exactly $m$ doublings. At every earlier test the position is at most $5a_0/8$. The two incoming branches at the test have momenta $c+o(1)$ and at most $c/2+o(1)$, respectively, so the inverse branches are separated as well.

Removing the position marker leaves the first pair
\[
         (a+q/\Lambda,\; cr'+(r')^2 \Lambda p).
\]
Transfer the header to the second pair. Each symbol removed divides the remaining momentum by the digit radix. This leaves the first pair at $(q,cr'/\Lambda+(r')^2p)$. With the other two pairs holding the control strings, scale this momentum by $\Lambda/r'$ and its position reciprocally, subtract $c$, and undo the scaling. The count $\log_2 \Lambda+m$ is known and the momentum stays bounded by $c+o(1)$. Scaling the resulting pair $(q,(r')^2p)$ by $(r',1/r')$ gives the desired $(r'q,r'p)$. On removing the header the other two pairs already have the desired scale.

The reversed word uses the receiving link, with the same margins. Between repetitions the changes of header placement cancel. A single link costs only powers of $\Lambda,M$ in derivatives and the total scale change costs at most $M^g$.
\end{proof}

\section{Dependence on the masses and angular momentum}\label{sec:parameters}

We must return a box of size $L^{-1}$ using parameter values known with less accuracy than $L^{-1}$. We arrange that the linear effect of the missing digits is a prescribed translation. In particular, we can make it zero during a long excursion, or use it to read the missing digits and then remove it.

Take $I$ from \cref{lem:rank} with $0<j<1$ and put
\begin{equation}\label{eq:beta}
  \beta=\tfrac14(1+j,\ 1+j+\mu_1,\ 1+j+\mu_2),\qquad
  A_\beta=\D_\alpha\beta .
\end{equation}
All three entries lie in $(0,1)$ and have derivative $1/4$ in $j$. This will allow us to keep their binary expansions away from the same subdivision boundaries by varying $j$ alone. Let $\beta_*$ be the truncation of each entry to $b_*$ binary places, where
\begin{equation}\label{eq:bits}
          .915 H\le b_*\le .92 H .
\end{equation}
Inverting \eqref{eq:beta} gives $\alpha_*$ with $|\alpha-\alpha_*|=O(L^{-.915})$. These finite strings provide all the numerical information about the parameters used by a passage. In the usual placement each string is divided in halves between the two axes of its pair in \eqref{eq:static}.

\subsection{Recovering the parameters at either end of a passage}

The crossed map in \eqref{eq:cross} lets us choose positions freely at both ends of a passage but then determines all the momenta. We use the three position axes on each side to duplicate a long common prefix. The part available only on the opposite side is then short enough to recover in a single evaluation of the direct or inverse map.

\begin{lemma}\label[lemma]{lem:carry}
For any compact or long passage we can prescribe positions approaching the selected nodes and complete them by \eqref{eq:cross} at $\alpha_*$ to centers $z^s,z^r$ determined by the strings and header. There are reversible nominal changes from the usual placement with displacement $U$ to $z^s+U$, and from $z^r+U$ to the usual placement with displacement $U$, for $|U|\le L^{-.905}$. The centers and the required jets of the passage at $\alpha_*$ admit bit queries to every fixed power accuracy.
\end{lemma}

\begin{proof}
At both transfers the header is prescribed with empty temporary fields, so the shifts $u_b$ in \eqref{eq:gateway} are known. We describe decoding at either end. At departure we use its inverse.

For each string write $A$ for its first $\lfloor .50H\rfloor$ bits and divide the rest consecutively into two parts $B_s,B_r$ of lengths differing by at most one. In each of the three position strings on side $e\in\{s,r\}$ put $B_e$ first, then $A$. For a digit string, depth $\theta$ means $\ell(\theta)$ digits of base $\sigma$. Since $B_e$ has at most $.21H+O(1)$ bits, it fits through depth $.22$. The common prefix fits between depths $.22$ and $.73$, including the digit gaps. In a long passage the three prefixes $A$ give the mass approximations used in \eqref{eq:count}. This fixes the same integer at both ends.

We use the rounding of \cite[\S9.3]{OIII} at a shorter depth. In the coordinates $(Q',P')$ of \eqref{eq:gateway}, the two positions $Q'_s,Q'_r$ determine $P'_s,P'_r$ by \eqref{eq:cross}. Initially all unused position digits are zero. Solve the crossed equations at $\alpha_*$ to deterministic dyadic accuracy $O(L^{-1})$. Round the result to the nearest multiple of $\sigma^{-m_p}$, where $m_p=\ell(.30)$, and split each of the $m_p$ centered base-$\sigma$ digits as
\[
           2^{a_s-6}b_i+c_i,\qquad
                   -2^{a_s-7}\le c_i<2^{a_s-7}.
\]
The corresponding position string in \cref{fig:digits} records the $b_i$ and the rounding residual in units of $\sigma^{-m_p}$ to the nearest multiple of $1/1024$. The $8m_p+O(1)$ bits fit between depths $.75$ and $.77$. A second crossed solve with these records inserted defines the centers. Write $P_H$ for the recorded contribution, including the residual, and $P_D=\sum_{i=1}^{m_p} c_i\sigma^{-i}$. The estimate of \cite[(9.2)]{OIII} gives
\begin{equation}\label{eq:pay}
           |P'-P_H-P_D|<.01\sigma^{-m_p},\qquad |P_H|<.02 .
\end{equation}
Indeed the insertion changes the momenta by $O(L^\eta t^2 L^{-.75})=o(\sigma^{-m_p})$ and $P'=O(\tau)$. The record retains the choice at any rounding tie.

\begin{figure}[ht]
\centering
\includegraphics[width=.9\linewidth]{digits.pdf}
\caption{One canonical pair at departure ($s$) and arrival ($r$). The numbers give digit depths. The narrow strip in each position string records $P_H$. The opposite block fits in the dashed interval on the momentum axis while the digits of $P_D$ remain readable.}\label{fig:digits}
\end{figure}

After the inverse transfer, the positions alone give $P_H$. Subtracting it in momentum units makes all digits of $P_D$ readable. Thus the local momentum is known to $O(L^{-.30})$, the local position is known from its digits, and $A$ gives $\alpha_*$ to $O(L^{-.50})$. Applying $f_\alpha$ at these estimates on the sending side, or its inverse on the receiving side, gives the opposite position in digit units to error
\begin{equation}\label{eq:predictq}
      C t^{-2} L^\eta\big(L^{-.30}+L^{-.50}\big)=o(L^{-.22}).
\end{equation}
By the digit margins in \eqref{eq:static}, the accuracy in \eqref{eq:predictq} suffices to recover the missing block on each axis. To justify the evaluation, start from the crossed solution with the estimated parameters and the unspecified opposite digits set to zero. Its distance from the direct input is at most $C L^\eta(t^2+L^{-.50})+O(L^{-.30})$, smaller by a power than the available radius $L^{-\eta}$. As in \cite[\S9.4]{OIII}, Taylor evaluation of fixed order therefore gives any prescribed power accuracy. The solves use only the encoded centers. The continuous displacement does not enter them.

Once all strings are accessible, the remaining change is reversible by the digit operations of \cite[\S9.5]{OIII}. First subtract the residual $P'-P_H-P_D$. By \eqref{eq:pay} the same digits remain readable during this translation, so they clear its controls. On each momentum axis the digits after depth $.30$ are now blank. Between depths $.30$ and $.55$ place the missing block ($B_r$ at departure, $B_s$ at arrival) by addition modulo two. The three complete strings now suffice to recompute and erase the old momentum digits and the rounding records. Each query masks the field being edited, returning zero on unused addresses. A permutation gives the usual placement.

Finally the inverse transfer changed the displacement to $(U_q/t,tU_p)$. Reciprocal scalings on the displacements restore $U$. All edits in between were translations on the selected digit intervals. At the restored cuts the displacement in digit units is $O(L^{-.905}t^{-2})=o(L^{-.87})$, so even the last digits retain their margins.
\end{proof}

\subsection{Prescribing and reading the linear response}

\begin{proposition}\label[proposition]{prop:reset}
For any of a fixed finite list of rational $6$-by-$3$ matrices $T$, a passage from the usual placement back to itself gives the nominal map
\begin{equation}\label{eq:reset}
     U\longmapsto U+T\Delta\alpha+\mathcal E(U,\Delta\alpha),
                         \qquad \Delta\alpha=\alpha-\alpha_* .
\end{equation}
It can be compact or include a long excursion of diameter at least $cR$. For $|U|+|\Delta\alpha|\le L^{-.91}$,
\begin{equation}\label{eq:reseterr}
 \|\D_U^a\mathcal E\|\le L^{.001}
      (|U|+|\Delta\alpha|)^{\max(2-a,0)}
           \qquad(0\le a\le h).
\end{equation}
The prescribed operations can be realized to any fixed power accuracy in $C^h$ and the diameter bound holds for the realized excursion.
\end{proposition}

\begin{proof}
Fix all strings, counts and centers at their values for $\alpha_*$. For one passage $f$ put
\[
 A_f=\D_z f_{\alpha_*}(z^s),\qquad
 \mathcal R_f=A_f^{-1}\left.\partial_\alpha f_\alpha(z^s)\right|_{\alpha=\alpha_*},
\]
where the latter derivative holds $z^s$ fixed. By \cref{lem:carry}, followed by the symplectic linear map $A_f^{-1}$ on the displacement, the centered map is
\begin{equation}\label{eq:corrected}
 U\longmapsto A_f^{-1}\big(f_\alpha(z^s+U)-z^r\big)
       =U+\mathcal R_f\Delta\alpha+O\big((|U|+|\Delta\alpha|)^2\big).
\end{equation}
In \eqref{eq:corrected} the differential in $U$ at the origin is the identity. Consequently the matrices $\mathcal R_f$ add under composition, and conjugating by $P$ (with $P^{-1}$ first) replaces $\mathcal R_f$ by $P \mathcal R_f$.

Take one separate triple of compact passages in \cref{lem:rank} for each output row $a=1,\ldots,6$. For each triple the conversion of \cite[(4.8) and \S10.4]{OIII} gives unit covectors $w_f$ such that the three rows $w_f \mathcal R_f$ form a matrix with inverse of norm at most $C\tau^{-C}$. Indeed one applies $A_f$ to undo the correction, converts the direct variation to the crossed one at fixed positions, and divides the selected component by $\tau$ before normalizing. These operations and their inverses cost powers of $\tau^{-1}$. The determinant estimate applies since $L^{-.915}=o(\tau^9)$ and the positions approach the prescribed nodes.

Let $\bar a$ be the conjugate coordinate of $a$. For each $f$ of triple $a$ choose a unitary $P_f$ in the real representation with row $\bar a$ equal to $w_f$. Use the conjugation
\[
                  (I_6+c_f e_a e_{\bar a}^{\,t})P_f .
\]
The first factor is a symplectic shear. It adds $c_f w_f \mathcal R_f$ to row $a$ of the response and changes no other row. Let $T_{\rm base}$ be the sum with all $c_f=0$, including the corrected long passage if present. We can therefore prescribe \emph{all} entries of $T$ by the six independent systems
\begin{equation}\label{eq:rows}
        \sum_{f\text{ in triple }a} c_f w_f \mathcal R_f
               =e_a^t(T-T_{\rm base}),\qquad 1\le a\le6 .
\end{equation}

Each compact passage and the optional long one has a separate pair of bands. The linear changes act on displacements alone and the temporary fields of the header are empty at a transfer. Hence the centers are independent of the solutions of \eqref{eq:rows}. All factors can be computed before the first passage. The unitary choices and symplectic factorizations use the pivots of \cite[\S10.4 and Lemma~8.1]{OIII}, chosen on finite approximations with a margin and held fixed for the exact factors.

The matrices, their inverses and their partial products have norms bounded by fixed powers of $R/\tau$. The same bounds hold for the analytic sizes and reciprocal radii of the centered maps. Since their number is fixed and each fixes zero at $\Delta\alpha=0$, shrinking the common radius by the product of first derivative bounds suffices for the composition. Cauchy's estimates followed by Taylor's formula give \eqref{eq:reseterr} for sufficiently small $\rho$ and $1/\kappa$. These choices also keep intermediate displacements within $L^{-.905}$ at changes of placement, including the partial linear products. The implementation estimate follows from \cref{lem:word} in \cref{ssec:orders}. By the subpassage estimates of \cite[Proposition~6.1]{OIII}, perturbations on the long arc grow by at most a fixed power of $R/\tau$ in its scaled variables, preserving the diameter bound after decreasing $c$.
\end{proof}

To use \cref{prop:reset} at successive scales, we choose the depths far enough apart to make the volume losses summable and close enough that the ratio of successive string lengths tends to one. We take
\begin{equation}\label{eq:scalei}
\begin{aligned}
       k_i&=i^2, &\Delta k_i&=k_{i+1}-k_i=2i+1, & n_i&=M^{(\kappa+1)\Delta k_i},\\
       H_i&=\kappa mk_i, &L_i&=2^{H_i}, & b_i^*&=\lfloor .92H_i\rfloor,\\
       w_i&=1+n_i^{-1/4}, &s_i&=L_i^{-1}w_i, & N_i&=n_i^6 .
\end{aligned}
\end{equation}
Here $s_i$ is the displacement scale at stage $i$. The ratio $n_{i+1}/n_i=M^{2(\kappa+1)}$ is fixed and $\log n_i=o(H_i)$. At depth $k_{i+1}$ the two string lengths $b_i^*,b_{i+1}^*$ satisfy \eqref{eq:bits} for all large $i$. They differ by $O(\log n_i)$.

Restrict $j\in I$ to the compact set $I_*$ defined by
\begin{equation}\label{eq:good}
 \operatorname{dist}(2^{b_i^*}\beta_a,\Z)\ge 2^{-i}
                 \qquad (i\ge i_0,\ 1\le a\le3).
\end{equation}
By \eqref{eq:beta} the length removed at stage $i$ is at most $C2^{-i}(|I|+2^{-b_i^*})$. Thus $|I_*|>0$ for $i_0$ sufficiently large.

\begin{lemma}\label[lemma]{lem:refine}
At depth $k_{i+1}$ and $j\in I_*$ there are compact passages changing the stage $i$ strings to the stage $i+1$ strings and conversely. On $|U|_\infty\le 2s_{i+1}$ both have map $\id+O_{C^h}(L_{i+1}^{-1/2})$ in $U/s_{i+1}$. A long passage with either length of strings and $T=0$ has the same bound and reaches diameter at least $cR$.
\end{lemma}

\begin{proof}
Write $L=L_{i+1}$. Use \cref{prop:reset} twice on separate bands with
\[
              T_+=\binom{A_\beta}{0},\qquad T_-=-T_+ .
\]
Keep the shorter strings in \eqref{eq:static} during both passages. To lengthen them we reserve a blank field in the header. To shorten them we first move the additional bits into this field and rearrange the shorter strings by a permutation. The field fits since $\log n_i=o(H_{i+1})$.

After the first passage the three position displacements equal $\beta-\beta_*$ up to $O(L^{-1})$. To read the additional bits we compare with the midpoints of the successive binary subdivisions of $[0,\zeta]$, $\zeta=2^{-b_i^*}$. By \eqref{eq:good} the true distances to the tested midpoints are at least $2^{-(i+1)-b_{i+1}^*}\gg L^{-1}$, and in units of $\zeta$ this bound is at least $2n_i^{-3}$ for large $i$. All coordinates have size at most $2\zeta$. Thus \cref{lem:fine} adds the additional bits modulo two to the reserved field, writing or erasing them as required. The second passage removes the linear displacement. For lengthening, a final permutation puts the new bits in their usual places.

The intermediate displacement is $O(L^{-.915})$. After normalization by $s_{i+1}$ the three bounds in \eqref{eq:reseterr} for orders zero, one and $a\ge2$ are respectively
\[
         O(L^{1+.001-2(.91)}),\qquad O(L^{.001-.91}),\qquad
         O(L^{.001}s_{i+1}^{a-1}).
\]
The linear translations cancel and the chain rule gives the claimed estimate. For the long passage it follows directly from \cref{prop:reset}.
\end{proof}

\section{The recursive passages}\label{sec:construction}

At each $W_{k_i}$ take separate entrance and exit boxes with identical placements up to translation. They contain the stage $i$ strings, the fixed program and data, the indices $i_0,i$, and blank temporary fields. In both boxes write $U=s_i x$. Our objective is a single passage $\mathcal P_i$ with coordinate map $P_i$ satisfying
\begin{equation}\label{eq:goal}
       P_i\ \text{symplectic on }Q_{n_i},\qquad
       \|P_i-\id\|_{C^h(Q_{n_i})}\le n_i^{-32}.
\end{equation}
The entrance domain $A_i$ of \cref{prop:passages} corresponds to $x\in Q$. Every visit to $A_i$ uses the same map $P_i$. Its location in the cube alone will determine which visit comes next.

\subsection{Placement and order of visits}

Use \eqref{eq:T} at $n=n_i$ with
\begin{equation}\label{eq:ratio}
        \lambda_i=\frac{w_{i+1}}{w_i},\qquad
        r_i=\frac{\lambda_i}{n_i}
            =M^{-\Delta k_i}\frac{s_{i+1}}{s_i}.
\end{equation}
These choices satisfy \eqref{eq:gap}. The last equality is the reason for the exponent $\kappa+1$ in \eqref{eq:scalei}. Going from depth $k_{i+1}$ to $k_i$ by the auxiliary links already gives the precise contraction required by the packing. The remaining placement can therefore be symplectic.

First shorten the strings at depth $k_{i+1}$ by \cref{lem:refine}. The $\Delta k_i$ links of \cref{lem:link} multiply the data in \eqref{eq:static} by $M^{-\Delta k_i}$. In the new digit units the static part is multiplied by
\begin{equation}\label{eq:shift}
             M^{-\Delta k_i}t_{i+1}/t_i
             =2^{-m\Delta k_i(1+10^{-5}\kappa)},\qquad t_i=L_i^{-10^{-5}}.
\end{equation}
By the divisibility of $m$, the factor in \eqref{eq:shift} is an integral power of $\sigma$. Each half string occupies less than depth $.50$ and the shift costs $o(H_i)$ leading zero bits. A permutation through the blank positions removes those zeros without moving the displacement. For the journey back to depth $k_{i+1}$ the inverse permutation precedes the links, and the additional digits are read after arrival.

We retain the longer header during transport. At the shallower end the two lengths differ by $O(m\Delta k_i)$ symbols for fixed $\kappa$. With the permanent fields and a counter on one stack, the other can gain or lose that many leading blank symbols by \eqref{eq:header}. The two indices determine the count, so the counter can be cleared on arrival. Both lengths obey the aspect bound there since $H_{i+1}/H_i\to1$.

Number the cubes lexicographically by their six grid indices, with address $0\le a<N_i$. Splitting each binary index in half gives the block and the index $v$ within it. On arrival at depth $k_i$ we place the displacement by
\begin{equation}\label{eq:placement}
      s_i r_i y\longmapsto
       s_i(c+\delta c_v)+s_i r_i g_v(y)=s_i T_{i,a}(y).
\end{equation}
The coefficients in \cref{lem:average} are fixed rational expressions in the grid coordinates, $1/\sqrt{n_i},\lambda_i,\lambda_i^{-1}$. Their bits are available by arithmetic on $O(H_i)$-bit inputs. Since $\zeta=s_i r_i$ satisfies \eqref{eq:zeta}, \cref{lem:fine}(i) supplies the shear factors. A translation of size $O(s_i)$ completes the placement. Reversing these steps removes the placement.

For $y\in X_{n_i}$ the image $T_{i,a}(y)$ is at least $c_0n_i^{-5/4}$ from all its faces. We may therefore read the six grid indices by \cref{lem:fine}(ii). Each comparison translates the relevant subdivision plane to zero and uses $\zeta=L_i^{-1}$. In these units the coordinates have size at most $2$ and the tested one has magnitude exceeding $2n_i^{-3}$, even after an $o(n_i^{-5/4})$ error in $x$. Adding the address modulo two to a field of $6\log_2 n_i$ bits either records it or clears a copy already there.

At $i_0$ use a short return from entrance to exit, nominally the identity on displacements. For $\mathcal P_{i+1}$ the itinerary of \cref{fig:passages} is realized as follows.
\begin{enumerate}
\item A long passage at depth $k_{i+1}$ uses the longer strings. Shorten them and go to $k_i$ with address zero.
\item Apply \eqref{eq:placement} at address $a$. Clear $a$ by reading the grid indices of the displacement, and enter $\mathcal P_i$.
\item At the exit read $a$ back from the displacement and undo the placement. If $a<N_i-1$, increment $a$ and repeat step~2.
\item At $a=N_i-1$ clear the known address, return to $k_{i+1}$, restore the longer strings and make a second long passage before reaching the exit.
\end{enumerate}
In particular every exit from $\mathcal P_i$ has the same continuation when the orbit is followed further. The index $i$ determines its successor and all the lengths there. No part of the address or of a higher-stage program has to be kept during $\mathcal P_i$.

We verify the separation of branches needed for a single finite prescription. At a join of two paths, a leading digit distinguishing the incoming paths makes their images disjoint. It can be erased by a test on unchanged data. At the exit this test is $i=i_0$, distinguishing the short return from the last long passage. Before placement the test is $a=0$, distinguishing arrival from a higher stage from a repetition. At the links it is the zero counter test, with separate sites for the two directions. The inverse operations give the splits. Inside each path the digit moves, comparisons and transfers have separated forward and backward tests by \cref{sec:operations}. Separate bands are assigned to the two long passages and the compact passages for both signs in each change of strings. Each band has a single adjoining path. Intermediate steps in the finite list can use private translates and waits as in \cref{sec:sections}, independently of the number of repetitions.

\subsection{Accuracy of the transitions}\label{ssec:orders}

A prefix of a word is its composition up to any intermediate step. The following derivative estimate will be used between consecutive copies of a previous passage.

\begin{lemma}\label[lemma]{lem:word}
Consider at most $L^C$ nominal maps on a fixed branch. Suppose each nominal step is symplectic up to a constant positive factor, every prefix and its inverse have differential bounded by $L^C$, and the accumulated factors and their reciprocals are at most $L^C$. On balls of radius $L^{-C}$ about the intermediate points suppose that the maps have derivatives through order $h+1$ bounded by $L^C$ and all tests keep their margins. Changing each step by at most $L^{-P}$ in $C^h$ changes every prefix by at most $L^{-P'}$ in $C^h$, for $P$ sufficiently large in terms of $C,h,P'$.
\end{lemma}

\begin{proof}
Let $\lambda_j^2$ be the symplectic ratio of the $j$th prefix. Dividing coordinates at that step by $\lambda_j$ makes the nominal prefixes symplectic. The change costs only fixed powers of $L$ in the hypotheses. By \cite[Lemma~8.4]{OIII}, after returning to the original coordinates the point errors are $O(L^{C_0-P})$ for a fixed $C_0$. The decisions therefore persist. All consecutive products of nominal differentials are bounded by $L^{2C}$, as each is a prefix differential times an inverse prefix differential. A step differential changes by $O(L^{C_1-P})$ by the second derivative bound. Telescoping the products with nominal final factors and perturbed initial factors bounds the largest perturbed product norm $K$ by $L^{2C}+O(L^{3C+C_1-P})K$, hence by $2L^{2C}$.

At order $j=2,\ldots,h$ a prefix derivative satisfies a linear recurrence with the same step differential and an inhomogeneous term polynomial in lower prefix derivatives and step derivatives through order $j$. Variation of constants bounds all these derivatives by fixed powers of $L$. In the difference of the two recurrences the change in a step derivative is $O(L^{C_1-P})$ by the spare derivative. Induction on $j$ now bounds the differences of prefix derivatives by $O(L^{C_j-P})$ for fixed $C_j$.
\end{proof}

For our maps the inverse differential has norm equal to that of the differential divided by the symplectic ratio. Only the links between depths contribute to this ratio.

We apply \cref{lem:word} to the transition before the first use of $P_i$, each transition from one use to the next, and the transition after the last use. The copies of $P_i$ themselves are estimated by \cref{lem:compose}. This distinction keeps the derivative estimates independent of the duration of a previously constructed passage.

First fix $h$, the polynomial degrees in \cref{lem:average}, the number of compact passages in \eqref{eq:rows}, and the finite operations required of the section. The analytic exponents of \cref{ssec:long} are independent of the reproduction orders. The additional inversions, factorizations and derivatives through order $h+1$ in \cref{sec:parameters} cost only fixed powers of $R/\tau$. Choose $\rho$ and $1/\kappa$ so small that $C(\rho+1/\kappa)<\eta$ for these exponents, and the fraction of $H$ used by the header sufficiently small for \cite[\S7]{OIII}.

On each of the transitions the hypotheses of \cref{lem:word} hold with fixed powers of $L_i$. Indeed the header sweeps cost powers of their aspects, the current digit moves cost at most $\sigma^{h_s}$ per axis and each magnification costs at most the reciprocal of its scale. Completed reads and changes of placement cancel in the displacement differential. During a shear the partial sums of its binary coefficients stay between zero and the prescribed coefficient. Inside an unfinished comparison \eqref{eq:test} gives polynomial bounds in $n_i$. There are only a bounded number of physical passages \eqref{eq:cross} per transition, and the links change scales by at most $M^{\Delta k_i}=L_i^{o(1)}$. Only the links change the symplectic ratio, by the square of their scale factor, so the inverse prefixes satisfy the required bounds as well. The margins at digit and sign tests are at least inverse powers of $L_i$.

The length and derivative bounds for the synthesis itself are those of \cite[\S\S7.3--7.6 and~8.3]{OIII}. Increasing a fixed accuracy exponent $P$ takes $O_P(H_i)$ coefficient bits and affine words of length at most $2^{O_P(\sqrt{H_i})}$, with bounded intermediate affine factors. The counted loops and queries of \cite[Lemmas~7.1--7.3]{OIII} have fixed power bounds, and the extra repetitions in \cref{lem:fine} cost $L_i^{o(1)}$. Thus the powers in \cref{lem:word} can be fixed before the final accuracy is chosen. Rescaling by $s_i,s_{i+1}$ or $s_i r_i$ costs at most further fixed powers.

Choose the synthesis and reproduction accuracies to give transition errors at most $L_i^{-2}$ in normalized $C^h$ coordinates. It suffices to take $P_0/\kappa$ larger than the exponent required by \cref{lem:word}, since $M^{-P_0 k_i}=L_i^{-P_0/\kappa}$. Include the extra derivative orders of \cite[(26.1)]{OII}. Now fix $M$ with the stated divisibility, the root section, the bands and the interval of \cref{lem:rank}. The remaining fixed data, including $m$ and the rational starting approximations, enter the program as strings. Taking $i_0$ large absorbs all fixed constants. The cutoff itself takes only $O(\log i_0)$ bits.

\subsection{Induction and section volume}

\begin{proof}[Proof of \cref{prop:passages}]
Fix $j\in I_*$. At stage $i$ abbreviate $n=n_i$, $N=N_i$ and $T_a=T_{i,a}$. Express the transitions in the $y$ coordinates of \eqref{eq:placement}. Thus $B_0$ ends with the coordinate change $T_0^{-1}$ at the first entrance, $B_a$ for $1\le a<N$ takes $T_{a-1}(y)$ at one exit to the next entrance expressed by $T_a^{-1}$, and $B_N$ takes $T_{N-1}(y)$ at the last exit to the normalized exit at stage $i+1$.

In these coordinates the first and last changes of scale cancel by \eqref{eq:ratio}. The intervening transitions undo one placement and make the next. The error from \cref{lem:refine} is $O(L_{i+1}^{-1/2})$, and conversion to grid coordinates costs at most fixed powers of $n=L_i^{o(1)}$. Together with \cref{ssec:orders} this gives
\begin{equation}\label{eq:B}
          \|B_a-\id\|_{C^h(X_n)}\le L_i^{-1/3}\le n^{-100},
                       \qquad 0\le a\le N .
\end{equation}
For \eqref{eq:B} to hold on one branch, we use that the address tests are at distance at least $c_0n^{-5/4}$ from the faces up to errors $o(n^{-5/4})$. The bounds for the parameter tests hold since $|y|_\infty<1$. Thus the branch is fixed on $X_n$ for each transition.

The initial short return has error at most $L_{i_0}^{-2}$, giving \eqref{eq:goal}. Assuming \eqref{eq:goal} at stage $i$, the next actual map is
\[
       P_{i+1}=B_N G_{N-1}B_{N-1}\cdots G_1B_1G_0B_0,
                 \qquad G_a=T_a^{-1}P_i T_a .
\]
By \cref{lem:compose}, starting in $Q_{n_{i+1}}\subset Q_n$ all intermediate arguments stay in $X_n$. In particular each input to $P_i$ lies in $T_a(X_n)\subset Q$, and its output lies in the same small cube, as required to recover $a$. Entrance and exit have the same symplectic form and displacement scale, so $P_{i+1}$ is symplectic. The estimate \eqref{eq:contract} gives
\[
       \|P_{i+1}-\id\|_{C^h(Q_{n_{i+1}})}
          \le C(n^{-48}+n^{-50}+n^{-94})\le n_{i+1}^{-32}
\]
because $n_{i+1}/n_i$ is fixed. This closes the induction.

The long passages at the two ends give (i) with $d_i=c\,2^{\lfloor\rho H_i\rfloor}$. In entrance coordinates the actual map to visit $a$ is
\begin{equation}\label{eq:visit}
       F_{i,a}=T_{i,a}V_{i,a},\qquad
       \|V_{i,a}-\id\|_{C^1(Q)}\le C(n_i^7 n_i^{-32}+n_i^6 n_i^{-100}),
\end{equation}
where $V_{i,a}$ is the prefix ending at $B_a$. By \eqref{eq:visit}, $V_{i,a}$ is injective on the convex cube $Q$ and maps it into $X_{n_i}$. The $T_{i,a}(X_{n_i})$ are disjoint. Since the actual visit maps preserve the physical section forms, this proves (ii).

Finally $\vol(A_i)=S_{k_i}^3 s_i^6$ by \eqref{eq:action} and the symplectic placements. The powers of $M$ telescope to give
\begin{align*}
 \vol(A_i)\prod_{\ell=i_0}^{i-1}N_\ell
   &= M^{-6(\kappa+1)k_{i_0}}\, w_i^6 \big(M^{2k_i} S_{k_i}\big)^3\\
   &\longrightarrow M^{-6(\kappa+1)k_{i_0}}\chi_0^3>0 .
\end{align*}
This proves (iii) and identifies the positive limit in \eqref{eq:intersection}. The product of the packing fractions is $\prod_{\ell\ge i_0}\lambda_\ell^6=w_{i_0}^{-6}$. At every finite stage the finitely many truncations are locally constant on $I_*$ by \eqref{eq:good}. For each choice of strings the maps vary continuously with the parameters on the selected patches. This gives the asserted compact pieces and completes the proof.
\end{proof}

\subsection*{AI Declaration}
The construction and proof were discovered by OpenAI's GPT-6.3 Astra under the direction of the author. The author takes full responsibility for the content.

\end{document}